\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.22in,textheight=8.8in,
            headheight=14pt,headsep=18pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,
            bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\allowdisplaybreaks[1]
\newtheorem*{mainanswer}{Main theorem}
\newtheorem{extension}{Theorem}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\newcommand{\E}{\mathbb E}
\DeclareMathOperator{\tr}{tr}
\hypersetup{
  pdftitle={Two sites per locus suffice for CASTER under general time reversibility},
  pdfauthor={Formal Phylogenetics},
  pdfsubject={Species tree inference from site pairs under the multispecies coalescent},
  pdfkeywords={CASTER, species tree, quartet, general time reversibility, coalescent}
}

\title[Two sites per locus for CASTER]{Two sites per locus suffice for CASTER under general time reversibility}
\author{Formal Phylogenetics}
\date{}

\begin{document}

\begin{abstract}
Zhang, Nielsen and Mirarab asked whether CASTER can recover a
species tree under general time-reversible substitution without
grouping nucleotides. Two sites per locus suffice under the
multispecies coalescent without a molecular clock. Loci are
independent and identically distributed. Sites evolve independently
given their shared genealogy and substitution process. The score uses
supplied equilibrium frequencies or estimates a common law.
With one site per locus, changing the probabilities of the same
mutation speeds can make all three quartet trees indistinguishable
even for a known generator.

Read opposite sides of a split in different columns and give
rare matches more weight. On a gene tree the mean score decreases
with total path length. Crossing the gene split counts the internal
edge twice.

As extensions, we show that fixed single-site weights work for
an irreducible generator exactly when an eigenvalue repeats.
Fitted weights work for any common generator and equilibrium law
if rates vary independently across populations.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The question}
A gene can have a different family tree from the species that carry it.
Trace a copy from each of two sister species back in time.
If the lineages reach a deeper population before merging, either
one can merge with a third lineage first. How much of each gene
do we need to read to recover the species tree?

CASTER scores the three possible pairings on each quartet of
taxa from the columns of a sequence alignment. The split
$ab\mid cd$ means that the paths from $a$ to $b$ and from $c$ to $d$
are disjoint in the unrooted tree. Sum the scores of a tree's
displayed splits over all quartets and observations. Consistency
means that the true tree wins with probability tending to one.

In \textit{Science} in 2025, Zhang, Nielsen and Mirarab
\cite[Discussion]{caster} asked whether one can assign statistically consistent weights
to sites or site pairs under general time-reversible substitution
(GTR) without lumping letters together, or whether there is a
fundamental obstruction. Their site-pair guarantee uses a grouping of
the nucleotides into two classes for which the grouped process remains
Markovian. Some GTR generators allow no such grouping.

Take independent, identically distributed loci under the
multispecies coalescent (MSC). Within a locus the sites evolve
independently given the gene tree and substitution process.
The process is stationary with positive equilibrium frequencies
$\pi$ and nonzero reversible generator $Q$ scaled by positive
rates that may depend on the population and time. No molecular
clock is assumed. By recovery we mean that for each fixed model
the true unrooted tree is the unique maximizer eventually almost
surely. Section~\ref{sec:main} specifies the model.

\subsection{The answer}
Two sites suffice. For $ab\mid cd$, compare the letters at $a,b$
in one column with those at $c,d$ in the other. Give extra weight
to matches of rare letters.

\begin{mainanswer}\label{thm:main}
The double match score~\eqref{eq:match} recovers the species tree
from one pair per locus. It uses only the letters and the locus
frequencies $\pi$. The generator, frequencies and rate functions
may vary jointly across loci. For common $\pi$, empirical frequencies at any one taxon suffice.

With one site per locus, no estimator is consistent throughout
this model. For a known four-state GTR generator with positive
off-diagonal entries and no nontrivial lumping, all three quartet
splits can give identical alignment laws. A hidden speed multiplying
all rates at a locus suffices. Its law can have common finite
support and mean one across the trees.
\end{mainanswer}

The score uses the full alphabet with the frequency information
of \cite[supplement, Base frequencies and Remark~2]{caster}.
The obstruction for single sites comes from changing the
probabilities of the speeds between trees. Speeds arbitrarily close
to one can compensate exactly for a change of topology, even
when the baseline rates are known.

\subsection{Extensions}
\label{sec:extensions}
The failure with a single site leaves a more specific question.
If we know the substitution generator and the equilibrium law,
when can we use a fixed table of site weights? Fix $Q,\pi$ across
loci. Each split on each quartet gets a real function of its four
letters, fixed before seeing the sample. The tables may depend on
$Q,\pi$ and on the taxon labels. They must work across species trees
and rate functions. No symmetry under relabeling is required.

\begin{extension}[Fixed site weights, Section~\ref{sec:fixed}]\label{ext:single}
A fixed single-site score recovers every species tree if and only if
the restriction of $Q$ to some communicating class has a repeated
eigenvalue. In particular, for irreducible $Q$ the criterion is
a repeated eigenvalue of $Q$.

If $Q$ has simple spectrum, choose any open interval of positive
rates. There exist constant terminal rates and one constant ancestral
rate, all in that interval, with the following property. Even given
these rates, any fixed comparison of two splits fails on a binary
species quartet displaying one of them. The limiting upper
probability of a strict win by the true split is at most $1/2$.
If the contrast has nonzero expectation on any resolved gene
quartet, the rival wins eventually almost surely on some such
species quartet.
\end{extension}

Here the failing tree may depend on the comparison. The rates are
chosen before the comparison. This obstruction needs no random
variation in rates across loci, and applies arbitrarily close to a
constant mutation rate.

Can one keep a single column per locus by learning the table from
the alignment? Choose any reference taxon. For each other taxon,
estimate the conditional distribution of the reference letter given
the letter at that taxon. The score in Section~\ref{sec:fit} uses
these tables to correct for different amounts of evolution on the
paths to the reference.

\begin{extension}[Fitted site weights, Section~\ref{sec:fit}]\label{ext:fit}
Fix a common, unknown $Q,\pi$. If the rate functions are independent
across populations within a locus, the fitted score~\eqref{eq:site}
recovers every species tree for any reference taxon. The same
columns can be used to fit the tables and to score the trees.
This includes arbitrary deterministic population rate functions.
\end{extension}

Independence here concerns entire functions. Rates at different
times in the same population may be dependent. The main theorem
rules out dropping all restrictions on dependence. The next result
shows what happens to this particular rule with just two speeds.

\begin{extension}[A shared speed, Section~\ref{sec:reverse}]\label{ext:reverse}
Fix any $Q,\pi$. On the species quartet $ab\mid cd$, give the
leaves age zero, both cherries age one and the root age $1+\delta$.
Use terminal rates $L,H,L,H$ in taxon order, where $0<L<H$,
and a common ancestral rate $u>0$. At each locus multiply all
rates by one of two distinct positive numbers with equal probabilities.
For all sufficiently small $\delta>0$, the fitted score has
$ac\mid bd$ as its unique maximizer eventually almost surely,
simultaneously for every reference.
\end{extension}

The multiplier law in Theorem~\ref{ext:reverse} is fixed. The
failure concerns this particular score. In fact, in this example
knowing the generator, ancestral rate and speed distribution lets
us recover the tree from single sites by~\eqref{eq:known}.

\subsection{Prior work}
Zhang, Nielsen and Mirarab \cite[Theorem~1 and supplement,
Propositions~1 and~2]{caster} prove consistency for single sites
under JC69 and F84 and for pairs under their lumpable Markovian
models. Their proof and Yu's JC69 comparison
\cite[Theorem~4.2.3]{yu} transfer a gene quartet advantage to
the species quartet by exchangeability. For a $k$-letter reversible
model, Yu's determinant comparison uses $2k$ sites per locus and
needs no equilibrium frequencies \cite[remark after (4.10) and
Theorem~4.2.4]{yu}. The double match uses two sites for every $k$.
Inverse frequency weights and traces occur in Allman, Rhodes and
Sullivant's $k$-mer distances \cite[Theorem~2.1]{ars}. Here the
trace combines different paths on one gene tree.

Lake's evolutionary parsimony \cite[(5)--(7)]{lake} uses linear
contrasts of site counts on a fixed quartet.
\v{S}tefankovi\v{c} and Vigoda \cite[Section~7.2, Lemma~22]{sv}
rule out linear tests on gene quartets for almost every fixed
Kimura three-parameter rate matrix when edge lengths may vary.
For Tamura--Nei, the coordinates of Casanellas, Homs and Torres
\cite[Proposition~5.11 and (5.4)]{cht} distinguish fixed topologies
even when fixed site scores fail on species trees. The MSC prescribes a particular distribution of gene quartets.
Theorem~\ref{ext:single} determines exactly which generators
allow a fixed comparison under this distribution.

Steel, Sz\'ekely and Hendy \cite[Theorem~3(2)]{ssh} showed that
unknown rate distributions can conceal the topology of a fixed tree
in a binary model. We adapt the eigenfunction interpolation of
\cite[Section~4]{rateSets} from fixed trees and smooth rate
densities to random genealogies and a common finite set of speeds.
Chifman and Kubatko's generic identifiability theorem
\cite[Theorem~5.1 and Section~6]{ck} treats discrete gamma rate variation and invariant sites.

For a fixed substitution class without a clock, Allman, Long and
Rhodes \cite[Theorem~4]{alr} prove that log-det distances recover the
species tree. Their Example~3 gives a failure for a mixture under
JC69. Vu-Le \cite[Section~5]{metal} derives
additivity of log-det distances for finite mixtures of independent
population rates. Theorem~\ref{ext:fit} uses the corresponding
factorization for random rate functions to obtain a site score.
Dasarathy, Mossel, Nowak and Roch \cite[Section~3 of the
preprint]{farris} use a stochastic Farris transform to modify
sequences. Our reference taxon implements a Farris transform
in each decay mode through inversion of frequency matrices.

\subsection{Proof strategy}
On a gene quartet the sum of the lengths of two disjoint paths
counts each pendant edge once. The other pairings count the
internal edge twice as well. The mean double match decreases with
this sum. A merger inside a species
cherry forces the gene quartet to favor the species split.
Otherwise, exchanging lineages above their first shared
population preserves the sum of pendant lengths.
The competing advantages then cancel even when the leaves
evolve at very different rates.

For the converse, consider slow substitution on the ancestral
branches of a species quartet. Its genealogy remains random, but
its site probabilities approach those of a star. At the star a
change of speed acts on each product of eigenfunctions by a single
exponential. Suitable speeds give enough independent probability
vectors that small changes in the tree can be offset exactly by
changing the probabilities of the speeds.

Fixed single-site tables allow a different use of the same
exponentials. If a table works as a species branch shrinks to zero
from either resolution, its expected contrast must vanish in the
limit. Varying the times of entry into ancestral populations reveals
which terms can cancel. Equal decay rates permit a cancellation
that survives on every genealogy. For a fitted score it is instead
the reference taxon that removes the effect of unequal terminal
rates.

\section{Proof of the main theorem}\label{sec:main}

Two questions about the genealogy enter the proof. For a pair
of columns we need to compare path lengths before averaging over
gene trees. For a single column we need to compare complete
distributions after that average.

\subsection{Sampling and recovery}
Take a rooted binary species tree on a finite set $X$ of at least
four taxa. Give each branch a positive finite duration in coalescent
units and extend an infinite ancestral population above the root.
Trace one lineage per taxon backwards. In each population every
pair of lineages merges at rate one under the MSC.
We call heights in this time scale ages, choosing an arbitrary
origin. When population sizes vary, contemporaneous samples in
calendar time can have different heights in coalescent units.

On a finite alphabet $\mathcal A$ with at least two letters, let $Q$
have nonnegative off-diagonal entries and zero row sums. The root
letter has a positive probability law $\pi$ satisfying
$\pi_iQ_{ij}=\pi_jQ_{ji}$. We assume $Q\ne0$. In population $D$ at
time $t$ the substitution generator is $\rho_D(t)Q$. The scalar rates
are positive and integrable on every bounded interval. The integral
along an edge is its substitution length $s$, so its transition matrix
is $P(s)=\exp(sQ)$. The rate functions can differ both between
populations and over time within a population.

Loci are independent and identically distributed. At a locus the
genealogy is independent of the substitution parameters
$(Q,\pi,\rho)$. We take all parameters measurable, the rate functions
jointly measurable in the draw and time. A site is one column of
letters at the leaves. A pair consists of two independent columns
conditional on the \emph{same} genealogy and parameters. These sampling conventions
follow \cite[supplement, pp.~S2--S3 and Remark~2]{caster}, using
the integrated coalescence rate as the time coordinate on each
branch. The scalar rates include the corresponding change of
units. We require neither a uniform upper bound on rates nor a
common lower bound on letter frequencies across loci.

For observations $Z_1,\ldots,Z_N$ and split weights $w$, the score
of an unrooted binary tree $T$ is
\[
  \mathcal W_N(T)=\sum_{\substack{A\subseteq X\\|A|=4}}
       \sum_{i=1}^N w_{T|_A}(Z_i).
\]
Here $T|_A$ is the split obtained by restriction. A tie for the maximum counts as a failure.

\subsection{From a gene quartet to the species tree}
Write $L$ for the sum of the pendant lengths of the unrooted gene
quartet and $x$ for its internal length, both in substitution units.
When we suppress a vertex, its two incident lengths add because
$P(s)P(t)=P(s+t)$. Detailed balance lets us put the root at either
end of the internal edge.

\begin{lemma}[Quartet comparison]\label{lem:transfer}
Suppose the scores are integrable. Conditional on the genealogy and
substitution parameters, suppose the two alternatives to the
displayed gene split have equal means and the displayed split has
an excess $F(L,x)>0$ for $x>0$. The function $F$ may depend on the
parameter draw. Then the expected score of the species split strictly
exceeds both alternatives, and the scores give recovery.
\end{lemma}

\begin{proof}
Fix the parameters. Restriction to a quartet preserves the MSC.
Indeed, ignore lineages with no sampled descendants in the quartet.
Mergers involving these lineages leave the retained ancestral
partition unchanged, and each pair of retained lineages still
merges at rate one when in the same population. Suppressing unused
parts of the genealogy preserves the letter law by stochasticity
and composition of transitions.

Apply the exchangeability argument of
\cite[Lemmas~4.2.2 and~4.2.3]{yu} and
\cite[supplement, proof of Proposition~1]{caster}.
On a caterpillar $(((a,b),c),d)$, call a merger of $a,b$ before
$c$ joins early. On a balanced quartet with cherries $a,b$ and
$c,d$, call a merger in either cherry before the root early.
An early merger has positive probability. It forces the gene split
$ab\mid cd$ with positive internal length almost surely.

Otherwise the lineages of $a,b,c$ are distinct at their first
meeting in one population. Exchange $b,c$ above that meeting.
This preserves the conditional law and interchanges $ab\mid cd$
and $ac\mid bd$. The path segments below the meeting may have
different substitution lengths. Each contributes once to $L$ in
either history, and the exchange changes neither $L$ nor $x$.
The contrast of the two conditional means changes sign. It thus
averages to zero on these histories. Exchange $a,c$ for the other
comparison. The early histories give strict positivity, which
persists on averaging over parameters.

The strong law gives the strict order of the sample sums eventually
almost surely for every quartet at once. Every different binary
tree disagrees on at least one quartet. Indeed two leaves form a
cherry precisely when every quartet containing both pairs them
together. If they are not a cherry, a branch off each end of their
connecting path supplies witnesses. Successively deleting one leaf
of a common cherry proves determination by quartets. Summing the
comparisons gives the unique maximum.
\end{proof}

\subsection{Two matches across columns}
Denote the columns by $U,V$. For example, if $U_a=A$ and $U_b=G$,
look for $V_c=A$ and $V_d=G$. A success counts $1/(\pi_A\pi_G)$.
Average over the orientations by setting
\begin{equation}\label{eq:match}
 H_{abcd}=\frac{\mathbf1\{U_a=V_c,\ U_b=V_d\}}{\pi_{U_a}\pi_{U_b}},
 \qquad
 w_{ab\mid cd}=\frac{H_{abcd}+H_{abdc}+H_{cdab}+H_{cdba}}4 .
\end{equation}
This expression is unchanged by swapping the columns, exchanging
the sides or reversing either pair.

\begin{lemma}\label{lem:pair}
The means in~\eqref{eq:match} conditional on a gene quartet
$ab\mid cd$ and its parameters are $\tr P(L)$ for the displayed
split and $\tr P(L+2x)$ for either rival. The former is strictly
larger for $x>0$. Each score is integrable.
\end{lemma}

\begin{proof}
Let $s$ and $t$ be the path lengths between the first two and
between the last two taxa of an ordered term. The joint law on
the first path is $\pi_iP(s)_{ij}$. The second path is read in
an independent column. Thus the conditional mean of the term is
\[
 \sum_{i,j}\frac{\pi_iP(s)_{ij}\,\pi_iP(t)_{ij}}{\pi_i\pi_j}
 =\sum_{i,j}P(s)_{ij}P(t)_{ji}=\tr P(s+t).
\]
Detailed balance gives the first equality. The disjoint paths have
sum $L$. Both paths in either crossed pairing use the internal
edge, giving $L+2x$.

To see strict decrease, write $\langle f,g\rangle_\pi
=\sum_i\pi_i f(i)g(i)$. The matrix $Q$ is self-adjoint in this
inner product, and
\[
 -\langle f,Qf\rangle_\pi
 =\tfrac12\sum_{i,j}\pi_iQ_{ij}(f(i)-f(j))^2 .
\]
Each diagonal entry $P(t)_{ii}$ is
$\|P(t/2)\mathbf1_{\{i\}}\|_\pi^2/\pi_i$. Its derivative is
nonpositive by this identity. At least one derivative is negative
at each $t$, since $P(t/2)$ is invertible and $Q\ne0$.
Finally the score is nonnegative and its conditional mean is at
most $|\mathcal A|$, even if some frequencies can be arbitrarily
small across loci.
\end{proof}

Lemmas~\ref{lem:transfer} and~\ref{lem:pair} give the recovery
assertion for supplied frequencies. For common $\pi$, take letter
frequencies in the first column at a fixed leaf. Stationarity and
the strong law give convergence to $\pi$. Assign zero to a term
with a zero denominator. Almost surely, eventually all denominators
are positive and the weights converge uniformly over the finite
pattern table. The error in the average score then tends to zero
even when the same data supply the frequencies. This argument
works for any strongly consistent estimate of the common law.

\subsection{Products of eigenfunctions}
To compare \emph{complete} single-column distributions, we use a
basis of functions on the pattern space. Write $Qf_j=-\lambda_j f_j$
for a real eigenbasis in the inner product above. The decay rates
$\lambda_j$ are nonnegative by the displayed quadratic form.
Choose $f_0=1$ and $\lambda_0=0$. A mode assignment $m$ chooses a
basis index $m_i$ for each leaf $i$. Put $k_i=\lambda_{m_i}$ and set
\[
   Y_m(Z)=\prod_i f_{m_i}(Z_i),\qquad
   c_m=\sum_u\pi_u\prod_i f_{m_i}(u).
\]
Here and below, products indexed by leaves refer to the four
leaves of the quartet.

\begin{lemma}\label{lem:tensor}
The $Y_m$ form a basis. On a gene quartet $q=ab\mid cd$ with
pendant lengths $s_i$ and internal length $x$,
\begin{align}
 \E_q Y_m &= \exp\bigl(-\textstyle\sum_i k_i s_i\bigr) B_{mq}(x),
 \label{eq:tensor}\\
 B_{mq}(x)&=\sum_{u,v}\pi_uP(x)_{uv}
   f_{m_a}(u)f_{m_b}(u)f_{m_c}(v)f_{m_d}(v). \notag
\end{align}
In particular $B_{mq}(0)=c_m$.
\end{lemma}

\begin{proof}
Expand each single-letter indicator in the eigenbasis, then
multiply to obtain every pattern indicator. The number of products
equals the dimension. Conditional on an internal endpoint, a pendant
edge multiplies the eigenfunction by $e^{-k_i s_i}$. The endpoint
pair has the joint law in~\eqref{eq:tensor}.
\end{proof}

\begin{lemma}\label{lem:separate}
If the decay rates are distinct, any open interval in $(0,\infty)$
contains constants $v_i$ for which
$\beta_m=\sum_i \lambda_{m_i} v_i$ are distinct over all assignments.
\end{lemma}
\begin{proof}
Each equality for two distinct assignments defines a proper
hyperplane. For example, put $v_i=b t^i$ for leaves numbered
$0,1,2,3$ and $b$ in the interval. Take $t$ near one outside the
finite set of roots of the resulting nonzero polynomials.
\end{proof}

\subsection{A family of species quartets}
Number the leaves $0,1,2,3$ and write $q_0=01\mid23$,
$q_1=02\mid13$, $q_2=03\mid12$. Let $j(q,o)$ be the mate of
$o$ in the pairing $q$. Consider a species caterpillar displaying
$q$ with outgroup $o$. Take the leaves at age zero. The cherry is
the pair excluding $o$ in $q$. Its lineages meet at age $\tau-h$, the third ingroup leaf joins
at $\tau$, and $o$ joins at $\tau+T$, where $0<h<\tau$ and $T>0$.
Let $D_i$ be the age at which the terminal population of leaf $i$
ends. Give it constant rate $v_i$ and all ancestral populations
constant rate $r$.

\begin{lemma}\label{lem:clocks}
The following construction samples the unrooted gene quartet and
its substitution lengths. All waiting times and choices are independent.
\begin{enumerate}
\item Run a rate-one exponential clock in the cherry for time $h$.
If it rings at $a<h$, the split is $q$ and the lineage from that
merger contributes $r(h-a)$ to the internal edge before age $\tau$.
\item With three ingroup lineages at $\tau$, wait a rate-three
exponential time and choose a uniform pair to merge. With two
ingroup lineages, wait a rate-one exponential time. Stop this
procedure at $\tau+T$ and include the outgroup.
\item Above the root, with $l$ lineages, wait an exponential
time of rate $\binom l2$ and merge a uniform pair, until one remains.
\end{enumerate}
Add $v_iD_i$ to pendant edge $i$. In the rest of the construction,
a lineage segment of duration $t$ contributes $rt$ to the edge
separating its descendants from the other leaves, adding contributions
for complementary sets. Evolving a column on this unrooted tree
gives the same letter distribution as the full population model.
\end{lemma}

\begin{proof}
The minimum of the pair clocks has the given rate, and its index
is independent and uniform. Memorylessness permits a fresh draw
when populations join. The first merged pair specifies the unrooted
split. With three lineages, one represents this pair. Until the
next merger, the pair contributes to the internal edge and the
singletons to their pendant edges. If the ingroup merges to one
lineage before the outgroup arrives, its remaining segment extends
the outgroup pendant edge. The last two lineages always contribute
to the same edge. This accounts for suppression of the root.

In particular if leaves $i,j$ coalesce at age $m_{ij}$, the length
between them is
\[
 v_iD_i+v_jD_j+r(2m_{ij}-D_i-D_j).
\]
These are exactly the path lengths in the rooted construction.
Indexing the possible first pairs by their split and which side
merges first permutes the uniform choices. This gives the same law of the six distances.

For clarity, these distances determine the gene quartet almost
surely. For split $ab\mid cd$ the sum $d_{ab}+d_{cd}$ is uniquely
smallest because $x>0$ almost surely. Half the difference from a
crossed sum is $x$, and $(d_{ab}+d_{ac}-d_{bc})/2$ is the pendant
length at $a$, with analogous formulas at the other tips. Detailed
balance and the semigroup identity therefore give the same conditional
pattern probabilities on the two descriptions of the genealogy.
Averaging gives equality of the column laws.
\end{proof}

\subsection{Why one column can lose the tree}
We adapt the star construction of \cite[Section~4]{rateSets}.
The first step is to make the contributions of the ancestral
populations small in substitution units. Coalescences in those
populations still have their usual probabilities.

Assume the $\lambda_j$ are distinct and
\begin{equation}\label{eq:fourth}
     c_m\ne0\quad\text{whenever all four indices $m_i$ are nonzero}.
\end{equation}
Call $m$ active if $c_m\ne0$. Choose $0<\varepsilon<1$ and use
Lemma~\ref{lem:separate} to choose $v_i$ in
$(1-\varepsilon,1+\varepsilon)$. On any labeling of the caterpillar,
take the three ages to be $n+1,n+2,n+3$. In the notation of
Lemma~\ref{lem:clocks}, replace the terminal rates by
$gv_i/(n+2)$ and set $r=g/(n+2)$, with speed $g>0$.
The $v_i$ stay attached to their taxon labels.

\begin{lemma}\label{lem:star}
At speed $g$ the single-site expectation of $Y_m$ tends to
$c_m e^{-g\beta_m}$ as $n\to\infty$ for every labeling. For inactive
$m$ it is zero for every $n$.
\end{lemma}
\begin{proof}
Use the same waiting times and pair choices for all $n$. The
durations between population mergers are one. Thus the ancestral
segments have finite durations independent of $n$ almost surely.
Their substitution lengths tend to zero, whereas each terminal
length tends to $g v_i$. Apply~\eqref{eq:tensor} and bounded
convergence. If $c_m=0$, some factor is constant
by~\eqref{eq:fourth}. On its side of any split the product is then
an eigenfunction. Move the internal transition onto that side by
reversibility. The factor $B_{mq}(x)$ is a single exponential times
$c_m$ and vanishes identically.
\end{proof}

It remains to pass from a common limit to \emph{exact} agreement
at finite $n$. We arrange for all speed laws to have mean one.

\begin{lemma}\label{lem:interpolate}
For all sufficiently large $n$, one can match all active expectations
across all labelings using mean-one laws with a common finite support
in $(1-\varepsilon,1+\varepsilon)$.
\end{lemma}
\begin{proof}
Let $M$ be the number of active assignments. Fix $0<\eta<\varepsilon/M$.
For $j=0,\ldots,M-1$, let law $j$ be the distribution of
\[
   g=1+\eta\sum_{\ell=1}^j \xi_\ell,
   \qquad \Pr(\xi_\ell=1)=\Pr(\xi_\ell=-1)=1/2
\]
with independent signs. Each law has the required mean and range.
For a labeling $\sigma$, let column $j$ of $A_{n,\sigma}$ be the
vector of active expectations averaged under law $j$. By
Lemma~\ref{lem:star} these matrices have common limit
\[
    A_{mj}=c_m e^{-\beta_m}\cosh(\eta\beta_m)^j.
\]
The nodes $\cosh(\eta\beta_m)$ are distinct since the $\beta_m$
are distinct and nonnegative. Hence $A$ is an invertible
Vandermonde matrix with nonzero row factors.

Let $b$ be the vector with all coordinates $1/M$. For each labeling
and all sufficiently large $n$ use the mixture weights
$A_{n,\sigma}^{-1}A b$. They tend to $b$ and are strictly positive
eventually, simultaneously for the finitely many labelings.
They sum to one because the all-constant assignment gives a row
of ones in every matrix. These mixtures have the same support,
the union of the supports of the laws $j$. Their active expectation
vectors are all $A b$.
\end{proof}

\begin{proposition}\label{prop:common}
Under~\eqref{eq:fourth} and simple spectrum, all labelings of the
species quartet above can give the same single-column law and the
same law of an infinite sequence of independent columns.
\end{proposition}
\begin{proof}
Fix a sufficiently large finite $n$. Lemmas~\ref{lem:star}
and~\ref{lem:interpolate} match every product expectation. By
Lemma~\ref{lem:tensor} they match every pattern probability.
Independent sampling gives identical product measures.
\end{proof}

\begin{example}\label{ex:positive}
Use the equilibrium law $\pi=(1,2,3,4)/10$ and generator
\[
 Q=\begin{pmatrix}
 -90&14&12&64\\
 7&-65&54&4\\
 4&36&-64&24\\
 16&2&18&-36
 \end{pmatrix}.
\]
The rows sum to zero and $\operatorname{diag}(\pi)Q$ is symmetric.
Besides constants, the eigenfunctions, written as lists of values,
are
\[
 (3,-5,-3,4),\quad (6,-5,4,-2),\quad (-6,-2,2,1)
\]
with decay rates $40,115,100$, respectively. For nondecreasing
tuples of four indices in $\{1,2,3\}$ in lexicographic order, the
values of $10c_m$ are
\[
 \begin{gathered}
 2598,\ 576,\ 432,\ 2262,\ 264,\ 696,\ 1194,\ -372,\\
 672,\ -624,\ 3378,\ -444,\ 1704,\ -1128,\ 1380 .
 \end{gathered}
\]
This verifies~\eqref{eq:fourth}. For any two distinct rows $i,j$,
compare their entries in the two columns outside $\{i,j\}$ and
the sums over those columns. Each comparison is unequal.
Thus $i,j$ cannot be in one block of a Markov lumping with another
block, since their rates into that other block would have to agree.
\end{example}

\begin{proof}[Conclusion of the main theorem]
Use Proposition~\ref{prop:common} with Example~\ref{ex:positive}
and a labeling for each split. For any rule returning a split, its
probabilities of success on the three models sum to one for each
sample size. Indeed, the three decision events partition one common
experiment. This remains true with independent randomization.
The probabilities cannot all tend to one. Yet
Lemma~\ref{lem:pair} applies to every one of these models when the
second column is available.
\end{proof}

\section{Which fixed site weights work?}\label{sec:fixed}

We prove Theorem~\ref{ext:single}. When two functions of a letter
decay at the same rate along a branch, exchanging their positions
on a tree leaves the pendant factors unchanged. The converse has
to exclude a different possibility. A comparison might work after
averaging over the coalescent even though it fails for individual
gene trees. To test this possibility we vary the time for which the
ingroup evolves before the outgroup arrives.

\subsection{A score from two eigenfunctions}
For $Qf=-k f$ and $Qg=-k g$, write $f_a=f(Z_a)$ and likewise
for $g$. Give $ab\mid cd$ the weight
\[
           f_a f_b g_c g_d + g_a g_b f_c f_d .
\]
States communicate if a path of positive jump rates connects them.
The graph is undirected by detailed balance.

\begin{lemma}\label{lem:minor}
The alternatives have equal means on a gene quartet displaying
$ab\mid cd$. For $x>0$ the displayed split has strictly larger
mean precisely when
\[
       f(u)g(v)-f(v)g(u)\ne0
\]
for some communicating $u,v$. Such a choice of $f,g$ of equal
decay exists exactly when one communicating class has a repeated
eigenvalue.
\end{lemma}

\begin{proof}
By~\eqref{eq:tensor}, at the internal endpoints $u,v$ the crossed
products both give $2f(u)g(u)f(v)g(v)$ after the pendant factor
is removed. Subtraction gives the excess
\[
 e^{-kL}\sum_{u,v}\pi_u P(x)_{uv}
          \bigl(f(u)g(v)-f(v)g(u)\bigr)^2 .
\]
For $x>0$, $P(x)_{uv}>0$ precisely on communicating pairs.
Indeed add a large scalar multiple of the identity to $Q$ to make
it nonnegative and use the exponential series. The scalar shift
only rescales the exponential. This proves the criterion.
A nonzero minor within a class means the restrictions of $f,g$
are linearly independent there. Conversely, extend two independent
eigenfunctions of the same eigenvalue on that class by zero to the
other classes. Some minor in the class is nonzero.
\end{proof}

The excess has exactly the form required by Lemma~\ref{lem:transfer}.
This proves sufficiency even with arbitrary variation in the rate
functions from locus to locus.

\subsection{Shrinking the cherry branch}
Fix the comparison of $q_0$ with $q_1$ and write $W$ for the
first weight minus the second. It is an arbitrary real function
of the four letters. Other comparisons follow by relabeling.
Call the contrast informative if it has nonzero mean on some
gene quartet with nonnegative pendant lengths and $x>0$.

Use the caterpillars in Lemma~\ref{lem:clocks} with split $q_0$
or $q_1$ and $h=\tau/(n+2)$. Keep $v_i,r$ constant. At $h=0$
the ingroup lineages all enter one population at $\tau$.
Call this the boundary experiment.

\begin{lemma}\label{lem:boundary}
For fixed $o,\tau,T$, the two expectations of $W$ converge to
its boundary expectation. A nonzero boundary expectation gives
a strict expected loss for the true split on one resolution for
all sufficiently large $n$.
\end{lemma}
\begin{proof}
Use common clocks. Almost surely the first waiting time in the
cherry is positive, so eventually the three ingroup lineages
reach age $\tau$ without a merger. Their pendant lengths up to
this age converge to $v_i\tau$. The rest of the construction is
common. The mean of $W$ given the gene quartet is bounded and
continuous in its lengths. Bounded convergence proves the limit.
Choose the resolution on which its sign favors the rival.
\end{proof}

We will show that, with suitable constant rates, zero boundary
expectations force $W$ to have zero mean on every gene quartet.
Expand in Lemma~\ref{lem:tensor} as
\[
 W=\sum_m a_m Y_m,\qquad
 B_{mq}(x)=\sum_d b_{mqd}e^{-\lambda_d x}.
\]
For the second expansion, write the product at the right endpoint
in the eigenbasis, apply $P(x)$ and take the inner product with the
left product. The $b_{mqd}$ depend on the modes, $Q$ and $\pi$
alone.

\subsection{The two waiting times}
Fix $m,o$. In the boundary experiment the terminal populations
contribute a common factor
$\exp(-\tau\beta_m-Tk_o v_o)$ to the expectation of $Y_m$.
Denote the remaining factor by $G_{mo}(T)$. The first pair
drawn for the ingroup, if needed before time $T$, determines a
uniform split $q$. For each $q,d$ put
\[
 \ell=r\sum_{i\ne o} k_i,\quad
 z=r(k_{j(q,o)}+\lambda_d),\quad p=r k_o,\qquad
 A=3+\ell,\quad B=1+z.
\]
The numbers $\ell,z,p$ are the rates of exponential decay in the
three stages with respectively three, two and one ingroup lineages.
Only $z$ depends on $q,d$.

\begin{lemma}\label{lem:clocksum}
Suppose $A,B,p$ are pairwise distinct for every $q,d$. Write
\[
  K(a,b;T)=\int_0^T e^{-as-b(T-s)}\,ds
           =\frac{e^{-bT}-e^{-aT}}{a-b}.
\]
Then $G_{mo}(T)$ is one third of the sum over $q,d$ of
\begin{equation}\label{eq:clocksum}
 Z_0 e^{-AT}+3Z_1 K(A,B;T)
     +3Z_2\frac{K(A,p;T)-K(A,B;T)}{B-p},
\end{equation}
where the $Z_i$ are independent of $T$ and
$Z_2=b_{mqd}/(1+2p)$.
\end{lemma}
\begin{proof}
Draw independent waits $u,w$ of rates three and one and the
uniform split $q$ in advance. Consider the term indexed by $d$
in the internal expansion. If $u\ge T$, the three ingroup
lineages each gain length $rT$. All four lineages reach the root.
Let $Z_0$ be the expectation of the remaining term above the root,
using the actual split drawn there in place of the unused $q$.
Multiplying by $\Pr(u\ge T)$ gives the first term.

If $u<T$ and $w\ge T-u$, only the singleton $j(q,o)$ and the
internal edge grow for time $T-u$. Call the expected remaining
term for three lineages above the root $Z_1$. The density of $u$
and survival probability of $w$ give
$3Z_1\int_0^T e^{-Au-B(T-u)}\,du$.

If $u+w<T$, the remaining time $T-u-w$ adds to the outgroup
pendant edge. The final wait $E$ above the root has rate one
and adds $2rE$ to the same edge. Hence
$Z_2=b_{mqd}\E e^{-2pE}$. The integral for this case is
\[
  3 Z_2\int_0^T e^{-Au}
            \int_0^{T-u} e^{-Bw-p(T-u-w)}\,dw\,du.
\]
Evaluating the inner integral gives the final term
of~\eqref{eq:clocksum}. Averaging over the uniform split proves
the formula.
\end{proof}

\subsection{What the outgroup reveals}
Only the last case in the preceding calculation can contribute a
term in $e^{-pT}$. This isolates the internal edge expansion from
the other aspects of the genealogy above the root.

\begin{lemma}\label{lem:extract}
One can choose $r$ anywhere in a prescribed open interval of
positive rates, outside a finite exceptional set depending only
on the basis and substitution model, so that for every $m,o$,
\[
 G_{mo}(T)=0\ \text{for all }T>0
 \quad\Longrightarrow\quad
 \sum_q e^{-k_{j(q,o)}x} B_{mq}(x)=0\ \text{for all }x>0 .
\]
\end{lemma}

\begin{proof}
Exclude the values of $r$ causing equalities among $A,B,p$.
Their constant terms are distinct. The exponentials with distinct
rates are linearly independent on the positive half-line, as one
sees by dividing out the slowest decay and passing to infinity.
Extract the coefficient of $e^{-pT}$ in~\eqref{eq:clocksum}, sum
and cancel the common nonzero factors. The result is
\[
    F_{mo}(r)=0,\qquad
    F_{mo}(t)=\sum_{q,d}
       \frac{b_{mqd}}{1+t(k_{j(q,o)}+\lambda_d-k_o)} .
\]
For each $m,o$ exclude in advance the finitely many zeros of
$F_{mo}$ if it is not identically zero. Hence vanishing at the
chosen $r$ implies the rational function vanishes identically.
Group terms with the same $k_{j(q,o)}+\lambda_d$. Every group
has coefficient sum zero. Indeed, multiply by its denominator and
evaluate at its pole, and then check the possible constant group.
Replacing each denominator's reciprocal by
$\exp(-(k_{j(q,o)}+\lambda_d)x)$ therefore still gives zero.
\end{proof}

\begin{lemma}\label{lem:rows}
Fix $m$ and $x>0$. Suppose that exchanging factors with the same
decay leaves the internal moments unchanged under the corresponding
permutation of the leaves. If the identities of
Lemma~\ref{lem:extract} hold for all four outgroups, all three
$B_{mq}(x)$ vanish.
\end{lemma}
\begin{proof}
Write $a,b,c,d$ for the successive values of $e^{-k_i x}$. Let
$U=B_{mq_0}(x)$, $V=B_{mq_1}(x)$ and $W'=B_{mq_2}(x)$.
The equations are
\[
 \begin{pmatrix}
 b&c&d\\ a&d&c\\ d&a&b\\ c&b&a
 \end{pmatrix}
 \begin{pmatrix}U\\V\\W'\end{pmatrix}=0.
\]
Sum the rows to get $U+V+W'=0$. Adding the first row to each
of the others gives
\[
 (a+b-c-d)U=(a+c-b-d)V=(a+d-b-c)W'=0.
\]
If $U,V$ are nonzero, the first two equalities give $b=c$.
The corresponding decay rates agree, so exchanging leaves $1,2$
gives $U=V$. The same argument applies to any two nonzero entries.
All nonzero entries would therefore be equal, contradicting
the zero sum.
\end{proof}

\begin{proposition}\label{prop:detect}
With simple spectrum one may choose $v_i,r$ in any given open
interval of positive rates so that every informative contrast has
nonzero boundary expectation for some $o,\tau,T$.
\end{proposition}
\begin{proof}
Choose $v_i$ by Lemma~\ref{lem:separate} and $r$ by
Lemma~\ref{lem:extract}. Suppose all boundary expectations vanish.
For each $o,T$ this gives
\[
   \sum_m a_m e^{-\tau\beta_m-Tk_o v_o}G_{mo}(T)=0
   \qquad(\tau>0).
\]
Separation in $\tau$ gives $G_{mo}(T)=0$ whenever $a_m\ne0$.
Equal decay means identical basis functions. Lemmas~\ref{lem:extract}
and~\ref{lem:rows} thus give $B_{mq}(x)=0$ for each such $m$ and
every $q,x>0$. By~\eqref{eq:tensor} the contrast is uninformative.
\end{proof}

It follows from Lemma~\ref{lem:boundary} and the strong law that
every informative contrast loses eventually almost surely on some
binary quartet. For an uninformative contrast the mean is zero
on every such quartet by conditioning on the genealogy. If the
variance vanishes there is a tie almost surely. Otherwise the
central limit theorem bounds the limiting upper probability of
a strict win by $1/2$. The choice of $r$ in
Lemma~\ref{lem:extract} is independent of the coefficients $a_m$.
The rate conditions range over all assignments and outgroups,
so they are unchanged under relabeling. The same rates therefore
work for every choice of the two splits.

\subsection{Several communicating classes}
When $Q$ is reducible, eigenvalues can agree between classes
without providing any two independent modes within a class.

\begin{lemma}\label{lem:group}
Suppose every communicating class has simple spectrum. For
each informative $W$ there are constant rates and a boundary
experiment with nonzero expectation of $W$.
\end{lemma}

\begin{proof}
Group the assignments $m$ by their numerical tuples
$\kappa=(k_i)_i$. Choose $v_i$ separating these distinct tuples
by the hyperplane argument of Lemma~\ref{lem:separate}. In each
group replace $B_{mq}$ by
\[
 B_{\kappa q}^*(x)=\sum_{m:\,(\lambda_{m_i})_i=\kappa}
                         a_m B_{mq}(x)
\]
and use the corresponding sums of $a_m b_{mqd}$ in
Lemma~\ref{lem:extract}. This time $r$ may depend on $W$.
The pendant factors, $\ell,z,p$ for fixed $q,d$, and the terminal
factor are common within a group. Thus the clock calculation and
separation in $\tau$ apply to these sums.

For equal decay rates the corresponding functions $f,g$ satisfy
$f(u)g(v)=f(v)g(u)$ whenever $P(x)_{uv}>0$, by
Lemma~\ref{lem:minor}. In~\eqref{eq:tensor} they may be exchanged
even if they occur at opposite endpoints. Consequently the grouped
moments satisfy the exchange condition in Lemma~\ref{lem:rows}.
If all boundary expectations vanished, each $B_{\kappa q}^*(x)$
would vanish. This would force zero expectation of $W$ on every
gene quartet.
\end{proof}

The same strict loss or zero-mean argument proves necessity in
Theorem~\ref{ext:single}. It is enough to use a species tree on
four taxa since the tables must work for every species tree.

\subsection{Examples and the role of a clock}
\begin{example}[Tamura--Nei]\label{ex:tn}
In the Tamura--Nei model \cite{tn}, write $\pi_R,\pi_Y$ for the
total purine and pyrimidine frequencies. For $i\ne j$ use
$Q_{ij}=\pi_j$ times the exchangeability, which is $a>0$ between
groups and $k_R,k_Y\ge0$ within the respective groups. The
nonconstant decays are
\[
       a,\qquad k_R\pi_R+a\pi_Y,\qquad k_Y\pi_Y+a\pi_R .
\]
Indeed, in order $A,G,C,T$ the corresponding functions are
$(\pi_Y,\pi_Y,-\pi_R,-\pi_R)$, $(\pi_G,-\pi_A,0,0)$ and
$(0,0,\pi_T,-\pi_C)$. Direct multiplication verifies the list.
The chain is irreducible. Fixed site weights exist precisely when
$k_R=a$, $k_Y=a$, or the last two decays agree.
\end{example}

The freedom to depart from a clock, even slightly, is important.
For a constant rate $\rho>0$ and leaves of age zero in coalescent units,
ordinary matches suffice for every $Q$,
\begin{equation}\label{eq:clock}
        w_{ab\mid cd}=\mathbf1\{Z_a=Z_b\}+\mathbf1\{Z_c=Z_d\}.
\end{equation}
Indeed a pair with species divergence age $v$ coalesces at
$v+E$ for a rate-one exponential $E$. Its match probability is
$\E\sum_i\pi_iP(2\rho(v+E))_{ii}$, strictly decreasing in $v$
by the diagonal argument of Lemma~\ref{lem:pair}, as in
\cite[Lemma~4.1]{alr}. On a balanced quartet each cherry has
smaller age than any crossed pair. On a caterpillar the outgroup
contributes the same age in every pairing and the ingroup cherry
has the smallest age. Thus the displayed sum wins in expectation
and the strong law applies.

\section{Fitting the site weights from a reference taxon}\label{sec:fit}

We prove Theorem~\ref{ext:fit}. The reference taxon supplies
information about the evolution between each leaf and the rest
of the tree. We use it to cancel a factor for that leaf in each
decay mode. The score does not require estimating the modes.

\subsection{The fitted rule}
Choose a reference $r\in X$, which may be inside or outside the
quartet being scored. Let $\widehat F_{xy}$ be the matrix of
empirical joint frequencies for the letters at taxa $x,y$, in
that order. Let $\widehat D_x$ be the diagonal matrix of the
letter frequencies at $x$. Set
$\widehat M_{xy}=\widehat D_x^\dagger\widehat F_{xy}$, where
the dagger takes reciprocals of positive diagonal entries and
leaves zeros in place. Thus $\widehat M_{xr}$ estimates the
conditional law of the reference letter given the letter at $x$.

For a single column $Z$ and distinct $x,y$ different from $r$,
define
\begin{equation}\label{eq:site}
  H_{xy}(Z)=\tr\bigl(
   \widehat M_{xr}^{-1}\widehat D_x^\dagger
   e_{Z_x}e_{Z_y}^{\mathsf T}\widehat M_{yr}^{-1}
                 \bigr),
\end{equation}
with $e_i$ a coordinate vector. Give a singular matrix inverse
the value zero and put $H_{xy}=0$ if $x=y$ or one taxon is $r$.
The split weight is
\[
  w_{ab\mid cd}(Z)=
       \tfrac12(H_{ab}+H_{ba})+\tfrac12(H_{cd}+H_{dc}).
\]
Only the tables for pairs with $r$ need to be fitted before
scoring a column.

\begin{lemma}\label{lem:matrix}
Let $d_{xy}$ be the random substitution distance on the gene tree
and put $R_k(x,y)=\E e^{-k d_{xy}}$. For distinct $x,y$ away from
$r$ the sample average of~\eqref{eq:site} is
\[
 \tr\bigl(\widehat M_{xr}^{-1}\widehat M_{xy}
                    \widehat M_{yr}^{-1}\bigr)
 \ \longrightarrow\
 \sum_j \frac{R_{\lambda_j}(x,y)}
             {R_{\lambda_j}(x,r)R_{\lambda_j}(y,r)}
 \qquad\text{almost surely}.
\]
\end{lemma}
\begin{proof}
The empirical average of $e_{Z_x}e_{Z_y}^{\mathsf T}$ is
$\widehat F_{xy}$. This gives the identity, including missing
rows. By stationarity and the strong law, each $\widehat M_{xy}$
tends almost surely to $\E P(d_{xy})$. These limits have the
same eigenbasis and strictly positive eigenvalues
$R_{\lambda_j}(x,y)$. Inversion is continuous at each of them.
Taking the trace in the eigenbasis gives the limit.
\end{proof}

\subsection{Independent variation across populations}
Fix a decay $k\ge0$ and write $R=R_k$. For leaf $x$ write $A_x(t)$ for the
integrated rate from $x$ to age $t$ along its ancestral populations.
Let $v_{xy}$ be the age of the species ancestor of $x,y$ and $H$
the age of the species root. For $t\le s$ on this path let
\[
 I_x(t)=e^{-k A_x(t)},\qquad
 U_x(t,s)=e^{-k(A_x(s)-A_x(t))},\qquad
 J_x(t)=\int_0^\infty e^{-u}U_x(t,t+u)^2\,du .
\]
Once two lineages meet in one population, the additional time
until their common ancestor has the rate-one exponential law.
Their rate paths from that meeting agree. Thus $J_x(v_{xy})$
averages the decay accumulated by both lineages during this wait.

The following factorization extends the independent population
rate calculation in \cite[Section~5]{metal}. Independence of the
rate functions means that each is jointly measurable in time and
its own population's randomness, and these sources of randomness
are mutually independent.

\begin{lemma}\label{lem:factor}
There are positive $L_x$ and positive symmetric $S_{xy}$ such that
\begin{align*}
 R(x,y)&=L_x L_y S_{xy}\qquad(x\ne y),\\
 v_{xy}\le v_{xz}&\quad\Longrightarrow\quad S_{xy}\ge S_{xz}.
\end{align*}
The second inequality is strict if the age inequality is strict
and $k>0$. The order includes auxiliary diagonal entries $S_{xx}$.
\end{lemma}

\begin{proof}
Set $L_x=\E I_x(H)$, $B_x(t)=\E U_x(t,H)$ for $t\le H$, and
\[
       S_{xy}=\frac{\E J_x(v_{xy})}{B_x(v_{xy})^2}.
\]
For $x=y$ take $v_{xx}$ to be its sampling age. The shared
path above $v_{xy}$ gives symmetry. For $x\ne y$ put $v=v_{xy}$.
The paths below $v$ from $x,y$ and the common path above $v$
use disjoint sets of populations. Consequently
\[
 \begin{aligned}
 R(x,y)&=\E[I_x(v)I_y(v)J_x(v)]\\
       &=\E[I_x(v)]\,\E[I_y(v)]\,\E[J_x(v)],\\
 L_x&=\E[I_x(v)] B_x(v),\qquad
 L_y=\E[I_y(v)] B_x(v).
 \end{aligned}
\]
This gives the claimed product.

If $v=v_{xy}<v_{xz}=w$, couple the same exponential wait at
both ages. The path from $v$ to $v+u$ is shorter than the path
from $v$ to $w+u$, so
\[
 J_x(v)\ge U_x(v,w)^2 J_x(w)
\]
with strict inequality for $k>0$. Both cuts are population
boundaries. Independence above and below $w$ gives
\[
  \E J_x(v)\ge \E[U_x(v,w)^2]\,\E J_x(w)
            \ge (\E U_x(v,w))^2\,\E J_x(w)
\]
and $B_x(v)=\E[U_x(v,w)]B_x(w)$. Divide to obtain the result.
Equal ages give equality directly.
\end{proof}

\subsection{From products to sums}
For distinct $x,y$ away from $r$, the contribution of this mode
to the limit in Lemma~\ref{lem:matrix} is
\[
          K_{xy}=\frac{S_{xy}}{L_r^2 S_{xr}S_{yr}}.
\]
For the next calculation use this formula on all pairs, even
those containing $r$.

\begin{lemma}\label{lem:geometry}
On a species quartet $ab\mid cd$, if $k>0$ then
\[
      K_{ab}+K_{cd}>K_{ac}+K_{bd}=K_{ad}+K_{bc}.
\]
The comparisons persist when entries involving $r$ are set to zero.
\end{lemma}
\begin{proof}
The smallest of the three similarities $S$ on any triple occurs
at least twice. Indeed the two oldest common ancestors have equal
age, so the order in Lemma~\ref{lem:factor} gives this assertion.
On four taxa the smallest of the three pairing products occurs
at least twice as well. To see this, take a pair of maximum
similarity, say $i,j$. For either remaining taxon $z$ the triple
property gives $S_{iz}=S_{jz}$. The crossed products are equal.
They are at most the product for $i,j$ paired together since the
other pair has similarity at least the smaller of the two cross
similarities. The argument permits repeated taxa.

For the distinct leaves of a displayed split, a rooted cherry of
the restriction, say $a,b$, has strictly greater similarity than
$S_{ac}=S_{bc}$ and $S_{ad}=S_{bd}$. Since
$S_{cd}\ge\min(S_{ac},S_{ad})$, the displayed product is strictly
larger. All pairing products acquire the same positive factor on
passing from $S$ to $K$. Moreover the weak product comparison on
$x,y,z,r$ gives
\[
  S_{xy}S_{zr}\ge\min(S_{xz}S_{yr},S_{yz}S_{xr}),
  \qquad K_{xy}\ge\min(K_{xz},K_{yz}).
\]
Thus the triple property holds for $K$ too.

Take a maximum pair for $K$ on the quartet. As above, its crossed
products coincide, so the pair belongs to the displayed split.
Call it $a,b$ after relabeling. Set $s=K_{ac}=K_{bc}$ and
$t=K_{ad}=K_{bd}$. Then $K_{ab}\ge\max(s,t)$ and
$K_{cd}\ge\min(s,t)$. At least one inequality is strict by the
product comparison. Addition proves the claim. Finally $K_{xr}$
is constant in $x$, so setting these entries to zero subtracts
the same amount from every split on a quartet containing $r$.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{ext:fit}]
Every zero mode contributes equally to all splits. Some decay is
positive since $Q\ne0$. By Lemmas~\ref{lem:matrix} and
\ref{lem:geometry} the limiting sum strictly favors each species
quartet. Almost sure convergence holds for all pairs simultaneously.
Quartet determination as in Lemma~\ref{lem:transfer} gives recovery.
A deterministic field satisfies the independence hypothesis by
taking all population laws to be point masses.
\end{proof}

\section{When all populations share a random speed}\label{sec:reverse}

In Theorem~\ref{ext:reverse} the same speed affects both sides
of the tree. The two slow tips respond alike to that speed, as
do the two fast tips. We show that this effect can outweigh the
common ancestry of each cherry. The log-det example in \cite[Example~3]{alr}
uses this mechanism for JC69. The calculation below applies to the
fitted rule for every nonzero reversible generator.

\subsection{A strict comparison at zero internal duration}
Use the balanced species quartet of Theorem~\ref{ext:reverse}.
Write $g$ for its random speed. For decay $k>0$ and terminal rates
$s,t$, put
\[
   R(s,t;d)=\E_g\frac{e^{-kg(s+t+2ud)}}{1+2kgu}.
\]
This is $R_k(x,y)$ for two leaves with these rates when $d=0$
within a cherry and $d=\delta$ across cherries. Indeed, the
terminal populations last for one time unit and the two lineages
then travel another $d+E$ time units each at rate $gu$, with $E$
exponential of rate one.

\begin{lemma}\label{lem:reverse}
For every sufficiently small $\delta>0$, simultaneously for all
positive decays,
\[
       R_k(a,c)R_k(b,d)>R_k(a,b)R_k(c,d)>
                          R_k(a,d)R_k(b,c).
\]
\end{lemma}
\begin{proof}
At $\delta=0$ set $A=e^{-kgL}$, $B=e^{-kgH}$ and $C=(1+2kgu)^{-1}$.
The ratio $A/B$ takes distinct values at the two speeds.
Strict Cauchy--Schwarz gives
\[
      \E[CA^2]\,\E[CB^2]>(\E[CAB])^2 .
\]
This is the first comparison at zero. It persists for small
$\delta$ by continuity. In the second comparison both factors on
the left are $R(L,H;0)$ and both on the right are
$R(L,H;\delta)$, strictly smaller for $\delta>0$. There are only
finitely many decays.
\end{proof}

\subsection{Why no choice of reference repairs the comparison}
For a split $xy\mid zr$ on the four taxa with reference $r$,
the only surviving pair in the limiting score for mode $k$ gives
\[
 \frac{R_k(x,y)}{R_k(x,r)R_k(y,r)}
 =\frac{R_k(x,y)R_k(z,r)}{\prod_{i\ne r}R_k(i,r)} .
\]
The denominator is common to all splits. Lemma~\ref{lem:reverse}
gives the same strict ordering for every positive mode, and
zero modes tie. Lemma~\ref{lem:matrix} uses no independence
between populations. It gives the asserted eventual unique
maximum at $ac\mid bd$ for all references at once, proving
Theorem~\ref{ext:reverse}.

\subsection{What the speed probabilities tell us}
The two-speed example and Proposition~\ref{prop:common} both have
a constant baseline rate $u$ in all ancestral populations. Allow
arbitrary deterministic rates on the terminal populations. Suppose
$Q$, $u$ and the law of the positive multiplier $g$ are known.
Write $D_{xy}$ for the substitution length of the species path
from $x$ to $y$ before multiplication by $g$.

Choose a positive decay $k$ of $Q$. The conditional matrix in
Lemma~\ref{lem:matrix} determines $R_k(x,y)$ by its action on a
corresponding eigenvector. The gene distance is $g(D_{xy}+2uE)$
with $E$ an independent rate-one exponential wait. Hence
\begin{equation}\label{eq:known}
 R_k(x,y)=F(D_{xy}),\qquad
 F(D)=\E_g\frac{e^{-kgD}}{1+2kgu}.
\end{equation}
Every term decreases strictly with $D$. Inverting $F$ thus recovers
the species distances from the single-column law. On each quartet
the displayed pair sum is uniquely smallest since the other sums
count the internal edge twice. This is the rate correction of
Waddell and Steel \cite[(2)--(3)]{ws} for a fixed tree, applied
to one decay mode with the extra denominator for coalescence.

\section{Discussion}\label{sec:discussion}

\subsection{Mathematical implications and limitations}
A second site lets us multiply path probabilities \emph{before}
averaging over genealogies and rates. Multiplying averages can
favor leaves simply because they respond alike to a change of
speed. In Proposition~\ref{prop:common} even the full pattern
distribution loses the tree when speed probabilities may vary.

Even when each population has its own constant rate, a list of
those rates does not specify where populations join. The paths
to the reference depend on those joins. The pair matrices are
estimable even under a shared speed. Independence across
populations ensures that the correction preserves the quartet
order.

The results concern consistency at a fixed model. In the family
of Proposition~\ref{prop:common}, the species branches separating
mergers have duration one in coalescent units, but their substitution
lengths tend to zero. The strict trace gap can therefore be small.
Rare letters also get large weights, and nearly singular
conditional matrices can amplify sampling errors.

\subsection{Open questions and promising directions}
How few speeds suffice to conceal the species tree from single
sites? Equation~\eqref{eq:known} shows why the interpolation in
Proposition~\ref{prop:common} must change the speed probabilities.
Theorem~\ref{ext:reverse} leaves open whether two speeds suffice
to match all patterns. For small supports one could try eliminating
the probabilities from the product expectations
in~\eqref{eq:tensor}.

Can two sites suffice when the equilibrium frequencies vary between
loci and are unobserved? A pooled estimate would weight a match
by the wrong law within a locus. Yu's determinant comparison
\cite{yu} avoids this information with longer loci. It would be
useful to know whether a different two-column statistic can remove
the frequency factors in the trace identity.

Finally, neighboring sites may have different genealogies because
of recombination. In that setting the two path lengths in the
double match need not be distances in one tree. One approach is
to condition on the genealogies of both sites and ask when the
histories that differ still cancel in the quartet comparison.

\subsection{AI usage}
The-Anh Vu-Le supplied the research question and initial arguments
and directed the research. AI tools were used in developing the
arguments and their formalization, searching the literature,
writing the paper and Lean code, and running the checks.
Separate AI sessions examined the mathematics, the literature
and the formal statements.
No claim of independent human verification or full human
understanding is made.

\subsection{Lean formalization}
The Lean library \cite{lean} defines the tree, the coalescent
sampling law, the finite-state substitution process and the
quartet objective. The positive results use independent waiting
times and uniform merger choices on a binary species tree.
The proofs cover the paired rule with supplied or estimated
frequencies, the fixed-table criterion including communicating
classes, and the fitted rule with its reversal. They include the
almost sure comparisons of sample scores. For~\eqref{eq:known}
Lean proves the inversion criterion and the quartet comparison.

For the negative results the sampler of Lemma~\ref{lem:clocks}
is proved to give exactly the column marginal of the general
population model on the specified binary species tree. The proof
identifies the joint distribution of the path lengths and recovers
the pattern law from them. Lean checks the boundary calculation,
the fixed-comparison failure bounds and the integer example.
It proves equality of the single-column and infinite product laws
and the success probability identity for any measurable split
rule. The independent randomization argument follows in prose by
conditioning on the random seed. The biological interpretation of
the coalescent and the time change from population sizes lie outside
Lean. The results concern
exact optimization and do not verify a tree-search implementation.

\end{document}